\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Polarization Obstructions and Angular Replacement in Burnett's High-Frequency Converse},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\divop}{div}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\arctanh}{arctanh}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\begin{document}

\title{Polarization Obstructions and Angular Replacement in Burnett's High-Frequency Converse}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 3 January 2027}

\begin{abstract}
Does every smooth spacetime sourced by a collisionless gas of massless particles arise as a high-frequency vacuum limit in the four original conditions of Burnett's converse? The answer is no, even when the approximating vacuum waves are free to use any angular distribution of directions and any smooth parameter-dependent identifications. We construct a smooth globally hyperbolic Einstein--Vlasov spacetime whose stress concentrates every representing gas into such narrow pencils that a fourth angular moment forces a nonsmooth component in the six-index derivative covariance: no vacuum sequence with locally uniformly integrable gradient squares can produce a $C^{26}$ product limit near an interior two-torus, so retaining $C^{26}$ regularity forces local $L^p$ divergence of first derivatives for all $2<p\le\infty$. The same metric admits a smooth punctured-shell source with arbitrarily small upper particle energy, as well as a whole-manifold exact vacuum sequence with bounded local $L^p$ moments for all finite $p$ and a continuous covariance. In contrast, on a second smooth spacetime sharing identical stress histories for two scalar gases, retaining a fourth-harmonic sky modulation exhibits a sharp regularity threshold at exponent $\beta=1/2$, controlled by an energy-weighted fifth-harmonic coordinate correction whose least squared cost in a common null-frame lift scales as $a^{2\beta-1}$ at launch crests, whereas replacing the angular distribution restores all four Burnett conditions. We establish an exact quadratic polarization-cost inequality, a joint transport--covariance feasibility criterion, and two positive dynamical mechanisms: local analytic optical reserves with sharp vanishing order under a strict leading-term condition, and successive transverse-strip separation realizing a continuous spectrum of inclinations on inhomogeneous slabs.
\end{abstract}
\maketitle

\section{Burnett's Converse and the Data to Be Preserved}
\label{sec:intro}

In the high-frequency limit of general relativity~\cite{Isaacson1,Isaacson2}, small-amplitude, rapidly oscillating vacuum gravitational waves generate an effective stress-energy tensor quadratic in the metric first derivatives. Burnett formalized this limit rigorously and posed a converse question~\cite{Burnett}: does every smooth spacetime sourced by a collisionless gas of massless particles arise as the high-frequency limit of exact vacuum metrics with uniformly bounded first derivatives and smooth weak limits of all first-derivative products?

The exact answer is \emph{no}, even when the approximating vacuum waves are permitted to replace the particle directions by an arbitrary angular distribution and to undergo arbitrary smooth, parameter-dependent diffeomorphic identifications. Yet changing the angular distribution is not always futile: on a second smooth spacetime carrying two massless scalar gases with identical stress histories, retaining the modulated sky encounters a sharp obstruction, whereas changing the sky distribution restores all four of Burnett's original conditions.

Throughout this work we use Lorentzian signature $(-+++)$, units $8\pi G_{\mathrm{N}}=c=1$, and zero cosmological constant. On a four-dimensional manifold $\mathcal M$ with smooth Lorentzian metric $g$, let $f\ge 0$ be a scalar distribution on the nonzero null cotangent bundle transported by the Hamiltonian flow of $\mathcal H=\tfrac12 g^{ab}p_a p_b$~\cite{Kinetic}:
\begin{equation}
  \{\mathcal H,f\}=0, \quad
  S_{ab}=G_{ab}(g)=\int p_a p_b f\,d\mu_{g,x}(p).
  \label{eq:EV}
\end{equation}
On the future null sheet the invariant volume element in an orthonormal frame is $d^3p/|p|$. One may set $f=0$ on the past sheet, or fold both sheets by covector reversal $p\mapsto -p$. Because $S$ is trace free, $G_{ab}(g)=\Ric_{ab}(g)=S_{ab}$.

The converse stated after Eqs.~(27)--(28) of Burnett~\cite[p.~94]{Burnett} asks for a one-parameter family of vacuum metrics on the same manifold converging to $g$ under the four conditions of~\cite[p.~91, Eqs.~(10)--(12)]{Burnett}. Writing $h_j=g_j-g$ and $Y_j=\nabla h_j$ for any fixed smooth connection $\nabla$, those four requirements are equivalent along sequences to
\begin{subequations}
\label{eq:burnett}
\begin{align}
  &\text{(i)}\quad \Ric(g_j)=0, \\
  &\text{(ii)}\quad h_j\longrightarrow 0 \quad\text{locally uniformly}, \\
  &\text{(iii)}\quad \sup_j \|Y_j\|_{L^\infty(K)}<\infty
      \quad (K\text{ compact}), \\
  &\text{(iv)}\quad Y_j\otimes Y_j \rightharpoonup \mu
      \quad\text{weakly, with } \mu \text{ smooth}.
\end{align}
\end{subequations}
Here weak convergence in (iv) is tested against smooth compactly supported tensor densities, and component norms use an auxiliary positive definite metric. Any continuous-parameter family yields a sequence; conversely, assigning $g_j$ to $1/(j+1)<\lambda\le 1/j$ (and $g_1$ for $\lambda>1$) and averaging constant compact-set thresholds over a locally finite precompact cover with a subordinate partition of unity recovers the smooth positive thresholds and majorants of~\cite[Sec.~II]{Burnett}, with the parameter held fixed in spacetime differentiation.

Three distinctions delimit the exact problem studied here. First, Eq.~\eqref{eq:burnett} is Burnett's \emph{converse} (realizing a given Einstein--Vlasov metric by vacuum waves), not the \emph{forward} conjecture (proving that high-frequency vacuum limits solve the massless Einstein--Vlasov system), for which transport results are established in generalized wave coordinates~\cite{Forward} and without a prescribed wavelength scale~\cite{Alexandre}. Second, no common second-derivative scale or higher-derivative hierarchy of the form~\cite[Eq.~(1.3)]{Survey} is imposed in~\eqref{eq:burnett}. Third, the premise~\eqref{eq:EV} allows any smooth nonnegative scalar on the nonzero null shell, whereas stronger matter hypotheses---such as a jointly smooth finite initial third radial intensity on a spacelike Cauchy surface (for which whole-manifold smooth covariances hold in the finite-moment topology~\cite{Wen140}), finitely many separated null dusts~\cite{One,Many,Double}, or $U(1)$-symmetric localized data~\cite{Polar,Dust}---exclude the angular concentration that drives our metric obstruction.

Crucially, the unknown limit $\mu$ in~\eqref{eq:burnett}(iv) is a \emph{six-index} tensor, not merely its two-index contraction sourcing $g$. It is therefore essential to distinguish three prescriptions of the data to be preserved:
\begin{enumerate}
  \item \emph{Metric.} Only $g$ on $\mathcal M$ is prescribed, with~\eqref{eq:EV} certifying that $g$ solves the massless Einstein--Vlasov system. Every angular and polarization law representing the same stress history $S$ is eligible.
  \item \emph{Angular energy.} For a smooth future unit observer $n$, normalize future null covectors by $-k(n)=1$ and fold opposite sheets by reversal. One prescribes the physical angular energy measure $dm_x(k)=\bigl(\int_0^\infty r^3 f(x,rk)\,dr\bigr)\,d\omega$, which satisfies $S=\int k^{\otimes 2}\,dm_x$.
  \item \emph{Polarization and radial spectrum.} Dividing the real symmetric covariance on the two-dimensional transverse trace-free screen space $H_k$ by four yields a positive matrix measure $F$ with trace $dm$. Equal polarization power corresponds to $dF=\tfrac12 1_{H_k}\,dm$. One may further prescribe the frequency-resolved energy on every compact nonzero frequency annulus at a common sequence of observation scales; the third radial moment $dm$ alone cannot detect radial redistribution at fixed direction.
\end{enumerate}
Homogeneous angular Fourier tests and frequency-annulus tests are defined precisely in Supplemental Material, Part~I, App.~B.3 and App.~E.7. We also study the \emph{finite-moment} variant of~\eqref{eq:burnett}, replacing (iii) by uniform local $L^p$ bounds for every finite $1\le p<\infty$, and we always state explicitly the regularity required of the full six-index tensor $\mu$.

The static focusing example of Ref.~\cite[Supplement, Part~II, Sec.~G7]{Wen140} excludes a global description by smooth single-valued real optical phases. That is a restriction on a representation of the waves. Here Theorem~\ref{thm:1} tests every exact vacuum sequence, while Theorem~\ref{thm:4} shows why failure for one prescribed angular distribution alone cannot settle the metric question.

Before introducing the two contrasting spacetimes, note the elementary gap between weak, continuous, and smooth covariances. Under~\eqref{eq:burnett}(i)--(iii) alone, sequential weak-star compactness in local $L^\infty$ always yields a bounded measurable product limit along a subsequence, without guaranteeing continuity (Supplemental Material, Part~III, App.~B). Conversely, for any continuous nonnegative scalar $f$ on the nonzero null shell whose stress $S$ is continuous, truncating the radial integral to $r\in[1/N,N]$ produces continuous approximations whose total energy increases to $S(n,n)$, uniformly on compacts by Dini's theorem. Positivity identifies the missing energy with the exact angular $L^1(S^2)$ error, so $x\mapsto I(x,\cdot)=\int_0^\infty r^3 f(x,r\ell)\,dr$ is continuous into $L^1(S^2)$ and the equal-power algebraic tensor $\mu_{\mathrm{eq}}$ of Eq.~\eqref{eq:mueq} below is always continuous (Part~I, Sec.~5.1; Part~III, App.~A). The decisive question is whether \emph{exact vacuum waves} can realize a smooth---or even $C^{26}$---six-index product with bounded first derivatives. Detailed technical proofs for the results below are collected in the three-part Supplemental Material (Parts~I--III), with section, theorem, and equation numbering kept local to each part.

\section{A Metric Obstruction No Replacement Gas Can Avoid}
\label{sec:obstruction}

Our first main result refutes Burnett's converse~\eqref{eq:burnett} at the metric level while exhibiting exact finite-moment vacuum realizations with a continuous covariance on the very same spacetime. Its full proof appears in Supplemental Material, Part~I, Secs.~2--5 and App.~A.

\begin{theorem}[Obstruction and weaker realization]
\label{thm:1}
There exist $U_0>0$, a smooth globally hyperbolic Lorentzian metric $g$ on
\begin{equation}
  \mathcal M=(-U_0,U_0)_u\times(-1,1)_v\times\mathbb T^2,
  \label{eq:domain}
\end{equation}
and a smooth nonnegative scalar $f$ satisfying~\eqref{eq:EV} on all of $\mathcal M$, with the following properties at any event $o$ on the section $u=v=0$:
\begin{enumerate}
  \item No vacuum family satisfies~\eqref{eq:burnett} on any neighborhood of $o$. More strongly, for \emph{every} sequence satisfying~\eqref{eq:burnett}(i), (ii) and admitting a $C^{26}$ full product limit $\mu$, the gradient squares $|Y_j|^2$ have no uniformly integrable subsequence on any compact box $K$ containing $o$ in its interior. In particular,
  \begin{equation}
    \|Y_j\|_{L^p(K)}\longrightarrow\infty, \qquad 2<p\le\infty.
    \label{eq:Lp-div}
  \end{equation}
  This holds after any smooth, parameter-dependent diffeomorphic identifications.
  \item There exists a single vacuum sequence on $\mathcal M$ satisfying~\eqref{eq:burnett}(i), (ii) and
  \begin{equation}
  \begin{split}
    Y_j\rightharpoonup 0,\qquad
    Y_j\otimes Y_j \rightharpoonup \mu_{\mathrm{eq}} \\
    \text{in every } L^p_{\mathrm{loc}},\quad 1\le p<\infty,
  \end{split}
  \label{eq:Lp-conv}
  \end{equation}
  where $\mu_{\mathrm{eq}}$ is continuous on $\mathcal M$, smooth off $u=0$, has polarization trace divided by four equal to $S$, and admits no $C^{26}$ representative near $o$. The approximating metrics can be taken as pullbacks from maximal globally hyperbolic vacuum developments.
  \item The scalar $f$ can be chosen as a smooth square on the full cotangent bundle, with finite energy and particle number on each Cauchy cut of the foliation~\eqref{eq:tau} and uniformly vanishing high-energy tail for observers with a common boost bound in a regular frame. One radial choice makes every fixed finite energy moment uniformly bounded for such observers; a second makes $f$ and $\sqrt{f}$ have bounded derivatives of every fixed order in regular phase-space coordinates. Every nonnegative angular density representing the same stress $S$ violates a locally uniform angular $L^p$ bound for all $p>37/34$.
  \item A third radial choice leaves the metric $g$, the angular law, and~\eqref{eq:Lp-conv} unchanged while keeping every particle energy below any prescribed positive upper bound for a fixed boost bound. Both $f$ and $\sqrt{f}$ remain smooth on the \emph{punctured} null shell with every fixed energy moment bounded, while the occupation is unbounded toward the null-cone vertex and admits no uniform lower energy cutoff.
\end{enumerate}
\end{theorem}

The theorem leaves open whether this metric admits~\eqref{eq:burnett}(i)--(iii) with a non-$C^{26}$ product limit, or~\eqref{eq:burnett}(i), (ii), (iv) with concentrating gradients whose squares fail uniform integrability. It excludes any realization with uniformly integrable gradient squares, including every $L^p$-bounded sequence for $p>2$, and in particular~\eqref{eq:burnett}(iii), producing a $C^{26}$ covariance near $o$, regardless of which gas or coordinate marking is used.

\subsection{Pointwise localization and the fourth-power test}

The first step extracts a pointwise microlocal representation of $\mu$ from the vacuum equation without assuming any characteristic wavelength scale (Part~I, Sec.~2.1).

\begin{lemma}[Pointwise symbol localization]
\label{lem:2}
Suppose~\eqref{eq:burnett}(i) and (ii) hold on a compact set $K$, the full product $Y_j\otimes Y_j$ converges weakly to a continuous tensor $\mu$, and $|Y_j|^2$ is uniformly integrable on $K$. Then at every interior point of $K$, in fixed coordinates, there exists a finite positive measure $\nu$ on real unit covectors $k$ and real unit symmetric matrices $A$ (Euclidean norms) such that
\begin{equation}
  \mu=\int (k\otimes A)^{\otimes 2}\,d\nu, \quad
  k^2 A_{bc}=k_b W_c+k_c W_b,
  \label{eq:symbol}
\end{equation}
almost surely with respect to $\nu$, where $k^2=g^{-1}(k,k)$ and $W_c=k^a A_{ac}-\tfrac12 k_c\tr_g A$. The non-null support ($k^2\neq 0$) consists purely of coordinate-gauge matrices $A=k\otimes b+b\otimes k$. For null $k$, writing $P$ for the transverse trace-free polarization of $A$ on the two-dimensional screen $k^\perp/\langle k^\sharp\rangle$,
\begin{equation}
  S=\frac14\int_{k^2=0} k^{\otimes 2}|P|^2\,d\nu.
  \label{eq:stress-rep}
\end{equation}
\end{lemma}

The proof mechanism requires no second-derivative control. Freezing the inverse metric in the principal divergence part of $\Ric(g_j)-\Ric(g)$ costs a divergence of $o_{L^2}(1)$, while quadratic connection products remain bounded in $L^1$. After an interior cutoff on a coordinate torus, the linearized Ricci divergence $D_j=\partial_\alpha(B^\alpha Y_j)$ satisfies $D_j=\divop o_{L^2}(1)+O_{L^1}(1)$ and vanishes distributionally. The operator $Q=(1-\Delta)^{-1/2}$ is compact from $L^1$ to $L^1$ (its integrable heat-kernel representation is approximable in $L^1$ by trigonometric polynomials), so $QD_j\to 0$ in measure. Because $Q\partial_\alpha$ is bounded on both $L^2$ and $L^4$, splitting $Y_j$ at height $M$ converts uniform integrability of $|Y_j|^2$ into strong $L^2$ convergence $QD_j\to 0$, i.e., $D_j\to 0$ in $H^{-1}$. Localizing by shrinking $L^2$-normalized bumps $\eta_r$ about $x_0$, forming the Parseval second-moment measures of $\partial(\eta_r h_j)$ on the unit spheres of $(k,A)$, and taking a diagonal weak limit $j\to\infty$, $r\downarrow 0$ forces the principal Ricci symbol $\sigma_0(k)A$ to vanish on the support of $\nu$, yielding~\eqref{eq:symbol}. Substituting the null kernel constraint $W=0$ into the quadratic connection contraction in $\Ric(g)$ annihilates pure gauge and produces~\eqref{eq:stress-rep}.

Lemma~\ref{lem:2} yields a linear observable of $\mu$ that detects a fourth angular moment while depending on the stress alone (Part~I, Sec.~2.2). Fix a smooth null frame $U,V,E,\bar E$ with $g(U,V)=-1$ and $g(E,\bar E)=1$. Near a central future direction parametrize normalized null covectors by a complex coordinate $w$,
\begin{equation}
  \bigl(k(U),k(V),k(E),k(\bar E)\bigr)=(-1,-|w|^2,\bar w,w).
  \label{eq:chart}
\end{equation}
For any trial center $w_*$ in a small cap, define two purely metric observables from $S$:
\begin{equation}
\begin{split}
  \rho &= S(U,U), \\
  D &= S(E+\bar w_*U,\bar E+w_*U) \\
    &\quad + S(V-|w_*|^2U,V-|w_*|^2U).
\end{split}
\label{eq:rhoD}
\end{equation}
The two nonnegative stress contractions in $D$ vanish simultaneously only along the single null line at $w_*$; crucially, the second controls even the antipodal direction omitted by~\eqref{eq:chart}. Ordering the slots of $\mu$ as derivative indices followed by two symmetric metric-perturbation pairs, define the linear functional
\begin{equation}
\begin{split}
  \mathcal B(\mu) ={}& \mu(V,V;\bar E,\bar E;\bar E,\bar E)
    -2\mu(V,\bar E;V,\bar E;\bar E,\bar E) \\
    &+\mu(\bar E,\bar E;V,V;\bar E,\bar E) \\
    ={}&\int A(X,X)A(\bar E,\bar E)\,d\nu,
\end{split}
\label{eq:Bdef}
\end{equation}
where $X=k(V)\bar E-k(\bar E)V$. Because $k(X)=0$, the first slot $A(X,X)$ annihilates every pure coordinate-gauge atom, null or non-null. On the null cone in chart~\eqref{eq:chart}, setting $m=E+\bar wU$ gives $X=-w(k^\sharp-wm)$, so the null constraint $W=0$ forces $A(X,X)=w^4 A(m,m)$. Writing $\alpha=A(m,m)$ and $\beta=A(\bar E,\bar E)$, one has $|P|^2=2|\alpha|^2$ and $|\beta-\bar\alpha|\le C|w||A|$ without fixing the second-slot gauge. Splitting the integral inside and outside the cap and applying Cauchy--Schwarz with~\eqref{eq:stress-rep} yields, for $D\le 1$,
\begin{equation}
  |\mathcal B(\mu)-2\rho w_*^4|
  \le C\bigl(\sqrt{D}+|w_*|^5\sqrt{\rho}\bigr).
  \label{eq:fourth-test}
\end{equation}
The observable $\mathcal B$ inherits the regularity of $\mu$, and the estimate uses no knowledge of which kinetic gas generated $S$.

\subsection{Coupled pencils, $C^{26}$ failure, and angular concentration}

To defeat~\eqref{eq:fourth-test}, the stress must remain smooth through the coupled Einstein--Vlasov evolution while $2\rho w_*^4$ develops an analytic pole on shrinking intervals. This is accomplished by the coupled construction proved in Part~I, App.~A.1--A.7.

\begin{proposition}[Coupled pencils]
\label{prop:3}
There exists a smooth solution of~\eqref{eq:EV} on~\eqref{eq:domain}, invariant under two transverse translations, with metric
\begin{equation}
  g=-2a\,du\,dv+h_{AB}(dy^A+b^Adu)(dy^B+b^Bdu),
  \label{eq:pencil-metric}
\end{equation}
$a>0$, $h>0$, such that on the null cut $v=0$ one has $a=1$, $b=0$, $h=r(u)^2 I$, and $r(0)=1$. With $U=\partial_u-b^A\partial_A$, $V=a^{-1}\partial_v$, and the smoothly orthonormalized transverse frame satisfying $E=(\partial_{y^1}-i\partial_{y^2})/(\sqrt{2}\,r)$ on $v=0$, there exist centers $u_j\downarrow 0$ and widths $\epsilon=\epsilon_j\downarrow 0$ such that on $v=0$, for $x=u-u_j=\epsilon s$ and $|s|\le 1$,
\begin{equation}
\begin{split}
  \rho &= \epsilon^2(x^2+\epsilon^2)^2/r^2,\quad
  w_* = \frac{\epsilon^2(x+i\epsilon)^4}{r(x-i\epsilon)}, \\
  w &= w_*(1+\epsilon^{32}\zeta)\ (|\zeta|\le 1),\quad
  D = O(\epsilon^{80}).
\end{split}
\label{eq:pencil-data}
\end{equation}
Here $w$ describes the angular support of the constructed gas, $\rho$ and $D$ hold for the metric stress, and $S$ vanishes to all orders at $u=0$.
\end{proposition}

The subtle feature of Proposition~\ref{prop:3} is preserving smoothness of the second moments under the \emph{coupled evolution}, not merely on $v=0$. In characteristic coordinates $(u,t)$ rescaled by $t=\epsilon^2 v$ and $Y=\epsilon y_{\mathrm{phys}}$, the longitudinal speed of a core particle at launch is
\begin{equation}
  \frac{du}{dv}=|w|^2=\frac{\epsilon^4(x^2+\epsilon^2)^3|1+\epsilon^{32}\zeta|^2}{r^2},
  \label{eq:drift}
\end{equation}
which vanishes at \emph{both} complex roots $u_c\pm i\epsilon$, whereas $w_*$ divides by $x-i\epsilon$. Thus core transport multiplies the mass flux by factors of $D=x-i\epsilon$ and $\widetilde D=x+i\epsilon$ symmetrically, keeping all stress numerators smooth across shrinking $\epsilon$---provided transverse twist $J_-$ and shear $(\partial_t^j h_{--})|_0$ do not reintroduce poles at $u_*=u_c+i\epsilon$. In each disjoint cell $I_j$ to the right of $u=0$, we place a fixed smooth rotationally invariant dust replacement, the narrow core packet, and one upstream positive control packet whose first angular harmonic controls twist and whose $K$ radial moments of the second angular harmonic control shear through time order $K$ on a curved plane-wave baseline with nonvanishing derivatives $F_0^{(j)}\neq 0$ ($0\le j<K$). Defining an auxiliary smooth residual map by temporarily subtracting homogeneous solutions of $(\partial_u-r'/r)Y=f_j$ on a complex plateau disk makes the implicit function theorem apply on an open parameter box, yielding strictly positive control modulations with $J_-(u_*,0)=(\partial_t^j h_{--})(u_*,0)=0$ ($1\le j\le K$). Inserting the cells from right to left with superexponential tolerances $B_j=2^{-j^2}$, re-solving the real characteristic evolution without derivative loss (via the regularized variables $d=|P|$, $N=P/d$, $\mathcal E=L/d^2$), and exploiting the one-sided vacuum gaps gives a smooth coupled solution on all of~\eqref{eq:domain} (Part~I, App.~A.1--A.6).

\emph{Mechanism of the $C^{26}$ contradiction.}---In~\eqref{eq:pencil-data}, $\rho\asymp\epsilon^6$, $|w_*|\asymp\epsilon^5$, and the angular width is $O(\epsilon^{37})$, so the error in~\eqref{eq:fourth-test} is $O(\epsilon^{40}+\epsilon^{28})$. Dividing by $\epsilon^{26}$ on the fixed line $v=0$, $y=y_0$ yields
\begin{equation}
\begin{split}
  \epsilon^{-26}\mathcal B(u_j+\epsilon s,0,y_0)
  &= 2r(u_j+\epsilon s)^{-6}\frac{(s+i)^{18}}{(s-i)^2}+o(1) \\
  &\longrightarrow 2\frac{(s+i)^{18}}{(s-i)^2}
\end{split}
\label{eq:pole}
\end{equation}
uniformly for $|s|\le 1$. If $\mu$ had a $C^{26}$ representative near $o$, Taylor expansion of $\mathcal B$ at the moving centers $u_j$ through degree $26$ would have uniform remainder $o(\epsilon^{26})$, forcing the uniform limit in~\eqref{eq:pole} into the closed finite-dimensional space of polynomials of degree at most $26$. Multiplying by $(s-i)^2$ and evaluating at $s=i$ gives a contradiction. Applying the argument to any subsequence with uniformly integrable $|Y_j|^2$ rules out every bounded subsequence in $L^p(K)$ for $2<p\le\infty$ (since boundedness in $L^p$, $p>2$, yields uniform integrability via tail bound $CM^{2-p}$), proving~\eqref{eq:Lp-div}. Because arbitrary smooth parameter-dependent pullbacks preserve $\Ric(g_j)=0$, they are equally excluded without any bound on the diffeomorphisms or their inverses.

\emph{Exclusion of regular replacement gases.}---For \emph{any} nonnegative measure $dM$ on the sky normalized to unit observer energy and satisfying $\int \ell^{\otimes 2}\,dM=S$, the metric bounds~\eqref{eq:pencil-data} give $c\epsilon^6\le M(S^2)\le C\epsilon^6$ and $\int d^2\,dM\le C\epsilon^{80}$, where $d$ is spherical distance from $w_*$ (Part~I, Sec.~4). Hence at least $c'\epsilon^6$ of the mass lies in a disk of radius $L\epsilon^{37}$ and solid angle $O(\epsilon^{74})$, forcing every angular density to satisfy
\begin{equation}
  \left\|\frac{dM}{d\Omega}\right\|_{L^p_\Omega}
  \ge c_p\epsilon^{-68+74/p},\qquad 1\le p\le\infty,
  \label{eq:Lp-sky}
\end{equation}
which diverges whenever $p>37/34$. By continuity of $\rho$ and $D$, these bounds persist on open neighborhoods for each $j$, excluding any locally uniform $L^p_\Omega$ bound even in the essential-supremum sense in position, and ruling out any replacement gas with jointly smooth finite initial third radial intensity on a spacelike disk through $o$. Notice that pointwise compression into at most nine null directions by Carath\'eodory's theorem (in the eight-dimensional normalized trace-free slice) does not contradict~\eqref{eq:Lp-sky}: pointwise choices need not commute with transport, and the obstruction~\eqref{eq:pole} probes variation across the pencils.

\emph{Radial spectrum choices and punctured-shell cutoff.}---On the final geometry, each packet in cell $j$ has a smooth squared transverse density $B_{jl}(u,P_{\mathrm{phys}})\,d^2P_{\mathrm{phys}}$. Multiplying by separated radial bumps $\phi(s)$ with $\int s^3\phi(s)\,ds=1$ produces the exact stress~\eqref{eq:EV}. Sending the minimal radial scale $S_j\to\infty$ makes the phase-space supports locally finite on the full cotangent bundle even over $u=0$; taking $S_j=2^{cj}$ bounds every fixed energy moment uniformly for uniformly boosted observers, while rescaling $f(x,p)\mapsto L^{-4}f(x,p/L)$ with rapidly growing packet scales $L$ bounds all phase-space derivatives of $f$ and $\sqrt{f}$ of every fixed order. Conversely, setting
\begin{equation}
\begin{split}
  s_{jl} &= \delta\,2^{-4j+l}, \\
  f_{jl}(u,P,s) &= B_{jl}(u,P)s_{jl}^{-4}\psi(s/s_{jl})
\end{split}
\label{eq:ir}
\end{equation}
($l=0,1,2$, $\delta>0$) commutes with null transport up to affine reparametrization and preserves the exact angular energy at every event (Part~I, App.~A.7). Now $E_p\le C\delta$ gives local finiteness on the \emph{punctured} null shell with smooth $f$ and $\sqrt{f}$ and arbitrarily small upper energy bound, while the superexponential stress decay $S(n,n)\le C_N 2^{-Nj}$ keeps every fixed energy moment bounded. Because the directional intensity peaks at $\ge c\epsilon^{-68}$ while $\int_0^{C\delta} r^3\,dr<\infty$, the occupation $f$ diverges toward the vertex with no uniform lower energy cutoff.

\emph{Whole-manifold continuous finite-moment realization.}---All metrics of the form~\eqref{eq:pencil-metric} share the common Cauchy temporal function
\begin{equation}
  \tau=\arctanh(u/U_0)+\arctanh v,
  \label{eq:tau}
\end{equation}
whose slices have finite volume and level-dependent normal boost bounds (Part~I, Sec.~5.1). Using the future unit normal $n$ to these cuts and $\ell=n^\flat+\omega^\flat$, define the equal-power covariance
\begin{equation}
\begin{split}
  P_{ab} &= g_{ab}+n_an_b-\omega_a\omega_b, \\
  \Pi_{ab,cd} &= \tfrac12(P_{ac}P_{bd}+P_{ad}P_{bc}-P_{ab}P_{cd}), \\
  \mu_{\mathrm{eq},mnabcd} &= 2\int \ell_m\ell_n \Pi_{ab,cd}\,dM_x.
\end{split}
\label{eq:mueq}
\end{equation}
Off $u=0$ this tensor is locally a finite sum of smooth packets; at $u=0$ it is continuous because $|\mu_{\mathrm{eq}}|\le C S(n,n)$. To realize~\eqref{eq:mueq} by exact vacuum waves, we replace the uninserted plane tail to the left of cell $j$ as a whole by a smooth annular transverse profile $P_{\mathrm{phys}}=\eta P_0$, obtaining smooth-intensity globally hyperbolic solutions $g^{(j)}\to g$ in every $C^k$ on $\mathcal M$ (Part~I, App.~A.8). Applying the global finite-moment vacuum theorem of Wen~\cite[Theorem~2 and Supplement Part~II, (G18)--(G20)]{Wen140} at each fixed stage $j$ (rescaling $f^{(j)}$ by $(8\pi)^{-1}$ to match its convention) yields vacuum pullbacks $G_{j,h}$ whose derivative rows obey centered Gaussian line-average bounds with variance at most $4G(g^{(j)})(n_j,n_j)\le C_K$ uniformly in $j$. Exhausting $\mathcal M$ by nested boxes and taking a diagonal sequence $g_j=G_{j,\eta_j}$ matching growing lists of $2m$-th moments and smooth pair tests establishes~\eqref{eq:Lp-conv} (Part~I, Sec.~5.2). On any box where a limiting row variance is bounded below by $c>0$, including the even-power tests forces $\liminf_j\|Y_j\|_{L^\infty}\ge\sqrt{c}\,((2m-1)!!)^{1/(2m)}$ for all $m$, illustrating how finite-moment Gaussian realizations fail~\eqref{eq:burnett}(iii) while the obstruction~\eqref{eq:Lp-div} rules out \emph{every} candidate with a $C^{26}$ product.

\section{Equal Stress Histories and the Sharp Angular Threshold}
\label{sec:threshold}

Before constructing a metric where angular replacement succeeds, observe that matching the stress at a single initial slice is far too weak. On a spatially homogeneous metric with unit lapse, zero shift, and inverse spatial metric $\operatorname{diag}(1,1,1+s(t))$ ($s(0)=0$), spatial covectors are conserved, so the energy density times spatial volume reads the sky average of $(1+s\omega_3^2)^{1/2}$. Equal weights on the six signed coordinate axes and the uniform sky share the same initial stress, yet their fourth moments in $\omega_3$ are $1/3$ and $1/5$, causing their energy histories to diverge by $-s^2/60+O(s^3)$ (Part~I, Sec.~1.2; Part~II, Proofs, Sec.~1; Part~III, Sec.~4). A valid replacement must preserve the \emph{entire stress history}.

\begin{theorem}[Equal stress histories and sharp angular threshold]
\label{thm:4}
Fix an integer $D\ge 1$ and $\beta\ge 0$. There exist a smooth plane-symmetric metric $g$ on a common two-sided coordinate box and two smooth nonnegative scalar sources on the punctured null shell solving~\eqref{eq:EV} with identical full stress histories throughout the box, constructed on separated initial cells of centers $x_j=2^{-j}$, half-widths $h_j=2^{-j-4}$, central densities $a_j=\exp(-j^2)$, and inclinations $2\arctan(a_j s)$ ($1<s<2$, smooth squared bump $d\beta(s)$) by taking the uniform azimuthal distribution multiplied at the backward initial longitudinal foot by
\begin{equation}
\begin{split}
  &1+\lambda a_j^\beta\cos(4\theta)\cos\bigl((x-x_j)/e_j\bigr), \\
  &e_j=a_j^{(5+\beta)/D},
\end{split}
\label{eq:mod}
\end{equation}
with $\lambda=0$ (unmodulated) and $\lambda=1/2$ (modulated). Both scalars have locally finite radial supports escaping to infinity and uniformly bounded positive energy moments; the unmodulated initial third radial intensity has summable sky $L^1$ norms at every longitudinal derivative order $q$, whereas the modulated norms diverge on launch plateaus for $q>D(1+\beta)/(5+\beta)$.
\begin{enumerate}
  \item With the continuous angular energy prescribed in the finite-moment topology, exact vacuum realizations obey Table~\ref{tab:threshold}. All positive entries retain equal polarization power and can also preserve the scalar's complete frequency-resolved radial spectrum on every compact nonzero frequency annulus at a common scale sequence.
  \item When only the \emph{metric} is prescribed, \emph{all four conditions}~\eqref{eq:burnett} hold on a fixed smaller box via the transverse-strip sequence of Theorem~\ref{thm:9}, whose physical angular energy is the continuum of inclinations carried on four signed meridians. Every replacement gas still concentrates on angular caps of area $O(a_j^2)$, forcing angular density peaks $\gtrsim a_j^{-1}$ whenever a density exists.
  \item Replacing the continuous inclination law by $s=1$ and $16$ uniform azimuths per cell (yielding countably many directions in total but at most $32$ active real columns per event after equal-power splitting) gives a separate metric sharing the identical stress-history contrast for which Table~\ref{tab:threshold} holds \emph{at bounded peaks}~\eqref{eq:burnett}(iii). In particular, $D=1$ separates locally Lipschitz from $C^1$ full products at bounded peaks.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\caption{Regularity of the attainable full six-index derivative covariance $\mu$ for the two equal-stress scalar gases of Theorem~\ref{thm:4} when the angular energy is prescribed (in the finite-moment topology for the continuous sky, and at bounded peaks for the $16$-azimuth variant). Here $C^{D-1,1}$ denotes locally Lipschitz derivatives of order $D-1$.}
\label{tab:threshold}
\begin{ruledtabular}
\begin{tabular}{@{}p{0.27\columnwidth}p{0.16\columnwidth}p{0.51\columnwidth}@{}}
Prescribed sky & Limit $\mu$ & Sharp boundary \\
\hline
Unmodulated & $C^\infty$ & Spatial screen representatives suffice. \\
Modulated, $0\le\beta<1/2$ & $C^{D-1,1}$ & $C^D$ impossible for \emph{any} polarization with uniformly integrable $|Y_j|^2$. \\
Modulated, $\beta\ge 1/2$ & $C^\infty$ & At $\beta=1/2$ the correcting coordinate square is bounded but need not decay.
\end{tabular}
\end{ruledtabular}
\end{table}

The full proof is in Supplemental Material, Part~I, App.~E (with metric restoration supplied by Part~III, Corollary~1 and App.~I). Because the plane-symmetric Hamiltonian depends on transverse momentum only through its squared length, the longitudinal foot $Y_j(t,x,s)$, redshift, and Jacobian are independent of azimuth $\theta$; inserting the fourth-harmonic multiplier~\eqref{eq:mod} at the actual backward foot $Y_j$ therefore leaves every component of the evolved stress (which contains azimuthal harmonics at most two) strictly unchanged. Whether the positive prescribed-continuous-sky entries of Table~\ref{tab:threshold} also admit bounded peaks~\eqref{eq:burnett}(iii) remains open.

\subsection{Whole-cap fourth-power obstruction and the energy-weighted fifth harmonic}

The exponent $\beta=1/2$ is governed by two exact calculations on the same null frame $(U,V,E,\bar E)$ of~\eqref{eq:chart} (Part~I, App.~E.1 and E.5). Retaining all directions inside the small cap of cell $j$ in the fourth-power functional~\eqref{eq:Bdef} gives the whole-cap inequality
\begin{equation}
  \left|\mathcal B(\mu)-2\int w^4\,dm_U\right|
  \le C_K\left(\int |w|^{10}\,dm_U\right)^{1/2},
  \label{eq:whole-cap}
\end{equation}
valid for any physical polarization law supported in the cap and any gauge covariance with locally bounded product trace. On $t=0$ at $x=x_j+e_j z$ ($|z|\le 1$), $w=a_j s e^{i\theta}$, so the fourth-harmonic signal $2\int w^4\,dm_U$ has size $a_j^{5+\beta}=e_j^D$, whereas the error on the right-hand side is $O(a_j^{11/2})$. For $\beta<1/2$, rescaling by $e_j^{-D}$ produces the uniform limit $2\lambda\cos z\int s^4\,d\beta(s)$, ruling out any $C^D$ full product by the same Taylor-polynomial contradiction as in Theorem~\ref{thm:1}, regardless of polarization. Conversely, for equal polarization power~\eqref{eq:mueq}, Taylor expansion in transverse momentum shows that the fourth-harmonic difference gains four powers of tilt $a_j$, so its $m$-th spacetime derivative on disjoint transported cells is $O_m(a_j^{5+\beta}e_j^{-m})$, yielding locally Lipschitz $(D-1)$-st derivatives ($C^{D-1,1}$).

\begin{figure}[!t]
  \includegraphics[width=\columnwidth]{Result.pdf}
  \caption{Analytic asymptotic scaling and angular-cancellation mechanism at the threshold $\beta=1/2$ of Theorem~\ref{thm:4}. (a)~Log--log plot of the exact asymptotic power law $a^{2\beta-1}$ versus central cell density $a$ for $\beta=1/4$ (divergent, $a^{-1/2}$), $\beta=1/2$ (critical plateau, $a^0$), and $\beta=3/4$ (decaying, $a^{1/2}$), freely normalized to unity at $a=1$. At launch crests, $a_j^{2\beta-1}$ governs the least squared coordinate-correction cost ($\asymp\delta^2/a_j$) in the common null-frame ($Z$) lift for matching the smooth unmodulated quotient while preserving the modulated sky. (b)~Azimuthal mode selection in the angular average. The energy-weighted fifth-harmonic coordinate correction $(1+\delta\cos 4\theta)b= -\delta e^{-5i\theta}e/(4r)$ pairs with the physical wave to cancel the fourth-harmonic modulation $\delta\cos 4\theta$ modulo pure coordinate squares.}
  \label{fig:scaling}
\end{figure}

At and above $\beta=1/2$, smoothness of the full product is restored \emph{without changing the physical angular law}. In the plane-adapted null coframe $(u,v,e,\bar e)=(U^\flat,V^\flat,E^\flat,\bar E^\flat)$ with $w=re^{i\theta}$ ($r\asymp a_j$) and $k=v+we+\bar w\bar e+|w|^2u$, the complex screen tensor $Z=(e+\bar w u)^{\otimes 2}$ defines the common null-frame lift with real orthonormal screen pair $\sqrt{2}\,\RePart Z,\sqrt{2}\,\ImPart Z$. Its equal-power product $e_k(Z,\bar Z)$ (using the product notation of Sec.~\ref{sec:cost}) has exact $+4$ azimuthal Fourier coefficient $r^4 e^{\otimes 2}\otimes(e^{\otimes 2}\circ u^{\otimes 2})$. Setting $\delta=\lambda a_j^\beta\cos((Y_j-x_j)/e_j)$ and shifting $Z\mapsto Z+K_k b$ with
\begin{equation}
  b=-\frac{\delta e^{-5i\theta}e}{4r(1+\delta\cos 4\theta)}
  \label{eq:fifth}
\end{equation}
makes the \emph{energy-weighted} coefficient $(1+\delta\cos 4\theta)b=-\delta e^{-5i\theta}e/(4r)$ a pure mode of azimuthal order $-5$. In the weighted integral over $\theta$, the mixed cross term $e_k(K_k b,\bar Z)$ selects the $+5$ Fourier coefficient of $e_k(K_k e,\bar Z)$, which equals $2r$ times the $+4$ coefficient above and cancels the fourth-harmonic modulation exactly modulo pure coordinate squares $G$ (and likewise on any rotated $16$-point grid).

Because $1+\delta\cos 4\theta\ge 1/2$, the squared $L^2(dm_U)$ cost of~\eqref{eq:fifth} satisfies
\begin{equation}
  \int |b|^2\,dm_U \le C a_j^{2\beta-1}.
  \label{eq:cost-scale}
\end{equation}
More sharply, on the launch core, evaluating~\eqref{eq:Bdef} in the $Z$-lift shows that a mixed gauge correction contributes an extra factor of $w$ in the second slot, costing at most $C a_j^5\sqrt{a_j}\,\|b\|_{L^2(dm_U)}$ to match a discrepancy of size $\asymp a_j^5|\delta|$. Hence the \emph{least squared cost} in the common $Z$-lift for matching the smooth unmodulated quotient is comparable to $\delta^2/a_j$, scaling as $a_j^{2\beta-1}$ at launch crests (Fig.~\ref{fig:scaling}). At the critical endpoint $\beta=1/2$, this cost stays bounded without decaying: the auxiliary trace of the pure coordinate square $e_k(K_k b,K_k b)$ is bounded below by a positive constant near launch crests and vanishes in the vacuum gaps, so the uncompleted product is discontinuous at $x=0$ and requires independent pure-coordinate completion (Sec.~\ref{sec:cost}) to achieve $C^\infty$.

Notice the decisive distinction between this half-order threshold and arbitrary metric realization: $\beta=1/2$ marks the divergence of the common-lift coordinate cost when the modulated angular law is \emph{kept fixed}, whereas allowing angular replacement onto the four signed meridians of Theorem~\ref{thm:9} eliminates the varying fourth harmonic entirely and achieves all four conditions~\eqref{eq:burnett} for every $\beta\ge 0$. Furthermore, for the continuous-sky finite-moment realizations in Table~\ref{tab:threshold}, applying the pseudodifferential gauge displacement of Sec.~\ref{sec:cost} to the annular wave construction of~\cite{CollapseIII} preserves the frequency-resolved spectral law $4\zeta_m\zeta_n\,dF_{\mathrm{raw}}$ on every compact nonzero frequency annulus (Part~I, App.~E.7).

\section{Polarization Cost, Coordinate Equivalence, and Joint Feasibility}
\label{sec:cost}

A rough product limit along one vacuum sequence need not obstruct the metric. Even on Minkowski space, the pullback by $y\mapsto y+u_j(x)$ with $u_j(0)=u_j'(0)=0$ and $u_j''(x)=\chi(jx)\cos(jx)$ (for a smooth step $\chi$ from $0$ to $1$ on $[0,1]$) gives vacuum metrics with $h_j=O(j^{-1})$, bounded $Y_j$, and $\partial_x h_{j,xy}\otimes\partial_x h_{j,xy}\rightharpoonup\tfrac12\mathbf{1}_{x>0}$, whereas the identity yields zero product. To decide which product components genuinely constrain radiation, we quotient out pure coordinate squares and price mixed physical--gauge terms at the available physical law (Part~I, Sec.~1.3 and App.~B).

At an event with tangent space $V$, set $E=\operatorname{Sym}^2 V^*\otimes\operatorname{Sym}^2(\operatorname{Sym}^2 V^*)$, $K_k b=k\otimes b+b\otimes k$, and $e_k(A,D)=k^{\otimes 2}\otimes(A\circ D)$ with symmetric average in the last two slots. Let $G\subset E$ span the pure coordinate squares $e_k(K_k b,K_k b)$ over \emph{all} real covectors $k$ (null and non-null), $C$ span the mixed products $e_k(P,K_k b)$ over null $k$ and transverse trace-free screen tensors $P$, and $T$ span $G+C$ together with $e_k(P,P)$ for null $k$. Write $\pi:E\to E/G$, $W=\pi(T)$, and $U=\pi(C)$ (here $U$ denotes a subspace, distinct from the null-frame vector of Secs.~\ref{sec:obstruction}--\ref{sec:threshold}).

Given a smooth unit observer $n$ and a physical polarization matrix measure $dF=R\,dm$ on the spatial screen $H_k$ (normalized to $-k(n)=1$, $R\succeq 0$, $\tr R=1$), factor $R=\sum_{a=1}^2 P_a P_a^*$ into two columns and define in an auxiliary orthonormal frame of $V^*$
\begin{equation}
\begin{split}
  A_F &= 4\int \sum_a \pi e_k(P_a,P_a)\,dm, \\
  D_{ka} b &= 8\,\pi e_k(P_a,K_k b), \\
  H_F &= \int \sum_a D_{ka} D_{ka}^*\,dm.
\end{split}
\label{eq:AFHF}
\end{equation}
Both $A_F$ and $H_F$ depend linearly on $F$ and are independent of the factorization.

\begin{theorem}[Polarization cost]
\label{thm:5}
The quotient $W/U$ has dimension nine, with coordinates given precisely by the trace-free stress tensor. Both polarizations on any nonempty open patch of null directions generate $U$. Moreover, if a vacuum sequence satisfies~\eqref{eq:burnett}(i) and (ii) with locally uniformly integrable gradient squares, physical polarization law $F$, and a full product limit $\mu$ of class $C^r$ ($r\in\{0,1,\ldots,\infty\}$), then the section $B=\pi\mu\in C^r(W)$ obeys on every compact set $K$ a finite constant $L_K$ such that, almost everywhere on $K$,
\begin{equation}
  |q(B-A_F)|^2 \le L_K^2\,q H_F q^*
  \qquad\text{for all } q\in W^*.
  \label{eq:cost-test}
\end{equation}
For $z=B-A_F$, the least squared $L^2(dm)$ norm of paired coordinate-gauge columns achieving $B$ in the chosen screen lift and auxiliary norm is $z^* H_F^\dagger z$ when $z\in\ran H_F$ (attained by $b_a=D_{ka}^* H_F^\dagger z$) and infinite otherwise.
\end{theorem}

The algebraic quotient theorem is proved by complexifying the null cone as rank-one $2\times 2$ matrices $k=x\otimes y$ in two-component spinors $x,y$ (Part~I, App.~B.1). Choosing dual spinors $[x,z]=[y,w]=1$, the two complex screen polarizations $P_+=(x\otimes w)^{\otimes 2}$ and $P_-=(z\otimes y)^{\otimes 2}$ give three polynomial readings modulo $G+C$ of bidegrees $(6,-2)$, $(2,2)$, and $(-2,6)$ in $(x,y)$. Only the nine-dimensional $(2,2)$ pairing survives, matching the nine independent entries of the trace-free stress $\tfrac14 k^{\otimes 2}|P|^2$. Necessity of~\eqref{eq:cost-test} follows from the positive microlocal defect measure of $|D|h_j$ on the vacuum symbol~\eqref{eq:symbol}: block Cauchy--Schwarz forces the mixed physical--gauge covariance block to be absolutely continuous with respect to $dm$, and taking the Schur complement bounds the Moore--Penrose gauge columns by the trace of the bounded full product density (Part~I, App.~B.3). Notice that uniform integrability localizes the symbol, whereas the locally bounded full product density supplies $L_K$; any additional gauge variance singular with respect to $dm$ contributes nothing to $B$.

Once a target quotient $B\in C^r(W)$ has been achieved with a locally bounded product density $\mu'$, restoring full $C^r$ regularity in \emph{all} six slots is always possible with bounded added peaks: choosing a smooth bundle splitting $J:W\to T$ and a local basis $g_\alpha=e_l(K_l b,K_l b)$ of $G$, one adds nonnegative differences $\chi(M-d_\alpha)g_\alpha$ via independent high-frequency coordinate displacements $\sqrt{2}\,N^{-2}a(x)g^{-1}b\cos(N l\cdot x)$ (Part~I, App.~B.3). Pure coordinate waves alter neither the metric nor the physical polarization law.

\subsection{Joint transport--covariance feasibility}

Theorem~\ref{thm:5} tests a fixed physical law at each event. To test whether \emph{any} change of angular and polarization law can remove a covariance obstruction across a compact Cauchy cylinder with initial cosphere $Z$, write $(x_t(z),p(t,z))$ for the null Hamiltonian trajectory launched from $z\in Z$ ($p^0>0$). A positive transported trace representing $S$ exists if and only if, for every smooth compactly supported symmetric test $Q$,
\begin{equation}
\begin{split}
  &\mathcal R Q(z)=\int Q^{ab}(t,x_t(z))p_a p_b\,\frac{dt}{p^0}\ge 0
  \quad (\forall z\in Z) \\
  &\qquad\Longrightarrow\quad s(Q)\ge 0,
\end{split}
\label{eq:transport-dual}
\end{equation}
where $s(Q)=\int Q^{ab}S_{ab}\,dV_g$ (Part~I, Sec.~1.4 and App.~F). By Hahn--Banach extension normalized against a strictly positive interior timelike test $Q_0=\chi(t)n^{\otimes 2}$, condition~\eqref{eq:transport-dual} yields a single finite positive launch measure $M$ on $Z$ with $s(Q)=\int\mathcal RQ\,dM$ (including entering rays on a truncated domain). Crucially, for any vacuum sequence with locally bounded $L^p$ first derivatives for some $p>3$, the forward transport theorem of Alexandre~\cite[Theorem~1, (M1)--(M2)]{Alexandre} supplies precisely this transported physical trace, even through caustics.

Let $dm_x\,dV_g$ denote the observer-normalized pushforward of $p(n)^2 dt\,dM/p^0$. Varying $M$ over all solutions of~\eqref{eq:transport-dual} (for a free sky), varying $F$ over all positive screen matrix measures with trace $dm$, and imposing on every compact box the Schur-complement block inequality
\begin{equation}
  \begin{pmatrix}
    H_F & B-A_F \\
    (B-A_F)^* & L_K^2
  \end{pmatrix} dV_g \succeq 0
  \label{eq:block}
\end{equation}
produces a single feasibility problem that is \emph{affine} in the unknown measures $(M,F)$, the quotient section $B\in C^r(W)$, and $L_K^2$. A change of angular and polarization law removes the obstruction to a $C^r$ positive vacuum-symbol covariance with transported trace if and only if~\eqref{eq:transport-dual}--\eqref{eq:block} is feasible with finite local bounds (Part~I, Sec.~1.4 and App.~F). Once local cost bounds, derivative bounds, and continuity moduli are fixed, compactness makes feasibility equivalent to simultaneous feasibility of all finite sublists of tests. Theorem~\ref{thm:1} fails~\eqref{eq:block} for every launch measure at $r=26$, whereas Theorem~\ref{thm:4} below $\beta=1/2$ fails at $r=D$ for the modulated trace yet succeeds at $r=\infty$ after angular replacement.

\subsection{From feasible corrections to exact vacuum waves}

Closing the gap from a feasible covariance correction in~\eqref{eq:cost-test} to exact vacuum waves distinguishes covariance size from wave maxima. Supplemental Material, Part~I, Sec.~1.5 and App.~C--E establish three dynamical bridges for a prescribed physical law $F$:
\begin{enumerate}
  \item \emph{Finite moments, including caustics.} On a regular finite slab with closed oriented slices, suppose $F$ is approximated by smooth annular parallel-transported polarization laws on smooth coupled Einstein solutions converging in $C^2$, with individual sky measures converging weakly in measure in the base. Then~\eqref{eq:cost-test} is both necessary and sufficient for realizing $F$ with a full $C^r$ product in the finite-moment topology (under spacetime weak convergence alone, sufficiency holds given a locally bounded measurable linear correction $b_a=L(x,k)P_a$). At each fixed stage, applying the annular wave construction of~\cite[Theorem~32.1, Lemma~34.12, Proposition~36.2]{CollapseIII} and pulling back by the inverse of $x\mapsto x+\psi_h(x)$, where $\psi_h$ is the order-minus-one annular readout with symbol $i g_i^{-1}L(x,k)v/\sigma$ multiplied by $h^2$, shifts each wave row $v\mapsto v+K_k Lv$ without altering its physical law or breaking uniform $2s$-th Wick-moment bounds (Part~I, App.~C.1).
  \item \emph{Bounded peaks at finite active multiplicity.} For separated or distinct optical graphs on a fixed box admitting a smooth coupled approximation, bounded physical absolute amplitude sums, and a uniform bound $N_*$ on the number of active correcting columns at each event (such as the $16$-azimuth cells of Theorem~\ref{thm:4}, where $N_*\le 32$), inequality~\eqref{eq:cost-test} is necessary and sufficient at bounded peaks~\eqref{eq:burnett}(iii). Converting half-power covariance columns $b_a$ to unit-polarization wave displacements $b_{ia}^{\mathrm{wave}}=(\sqrt{2}/\sigma)b_a$ yields
  \begin{equation}
  \begin{split}
    \sum_{i,a}|r_{ia}b_{ia}^{\mathrm{wave}}|
    &\le \sqrt{N_*}\left(\sum_{i,a}\frac{m_i}{\sigma_i^4}|b_{ia}|^2\right)^{1/2} \\
    &\le C_K\sqrt{N_*}\,L_K,
  \end{split}
  \label{eq:mult}
  \end{equation}
  explicitly showing why bounded cost alone does not control wave peaks when the number of simultaneously active directions grows (Part~I, App.~D.2 and E.4).
  \item \emph{Conversion at bounded peaks.} If an exact vacuum sequence already satisfies~\eqref{eq:burnett}(i)--(iii) with physical law $F$ (even with a merely measurable product limit) and the Gram operator is uniformly coercive, $H_F|_U\ge c_K 1$ ($c_K>0$) on compact boxes, then \emph{every} smooth quotient section $B$ of stress $S$ can be realized with bounded peaks while retaining $F$ (Part~I, App.~C.2). Because order-zero Fourier multipliers do not preserve $L^\infty$, the proof truncates the ideal order-minus-one displacements $w_j^q$ on the bad set $\{\mathcal M|D^2 w_j^q|>M\}$ of the Hardy--Littlewood maximal operator and extends their first jets from the good closed set by Whitney polynomials~\cite[Proposition~2.7]{GRS}, obtaining uniformly bounded Hessians whose limiting mixed columns remain invertible on $U$ for large fixed $M$.
\end{enumerate}

\section{Positive Mechanism I: Local Analytic Inversion, Optical Reserves, and Finite-Order Zeros}
\label{sec:local}

The conversion criteria of Sec.~\ref{sec:cost} require an underlying bounded-peak vacuum realization and a coercive mixed-cost Gram matrix $H_F|_U$. We now show how the local geometric theory of Supplemental Material, Part~II supplies both ingredients---including at finite-order zeros of the stress---by constructing positive countable optical representations with summable square-root amplitudes and explicit redundant ray reserves.

\subsection{Free angular law at a finite-order zero}

Consider a scalar-flat metric $g=\Omega^2 b$ with $b$ real analytic and $\Omega>0$ smooth near an event $o$. In coordinates $X=(t,x)$ orthonormal for $b$ at $o$, let $\mathcal P_d$ be the finite-dimensional space of symmetric homogeneous degree-$d$ spacetime tensor polynomials that are flat trace-free and divergence-free. For even $d\ge 0$ and any open sky sector $\Omega_{\mathrm{sky}}\subset S^2$, define the closed leading-radiation cone
\begin{equation}
\begin{split}
  \mathcal K_d(\Omega_{\mathrm{sky}})
  =\cone\bigl\{(-1,v)^{\otimes 2}P(x-tv): {}& \\
    v\in\Omega_{\mathrm{sky}},\ P\ge 0\text{ of degree }d\bigr\},&
\end{split}
\label{eq:Kd}
\end{equation}
writing $\mathcal K_d=\mathcal K_d(S^2)$ on the full sky. Here $P$ ranges over nonnegative homogeneous polynomials of degree $d$ on $\mathbb R^3$.

\begin{theorem}[Free angular law at a finite-order zero]
\label{thm:6}
Let $g=\Omega^2 b$ be scalar-flat near $o$, with $b$ real analytic and $\Omega>0$ smooth. Suppose $\Omega^2 S$ ($S=\Ric(g)$) is analytic, trace-free, and conserved for $b$, or is generated on $b$ by a massless gas with jointly smooth finite initial third radial intensity on a spacelike disk through $o$. Assume the first nonzero homogeneous Taylor term of $\Omega^2 S$ at $o$ has even degree $d\ge 0$ and lies in $\interior_{\mathcal P_d}\mathcal K_d$. Then on a fixed sufficiently small neighborhood of $o$, a $C^r$ quotient section $B\in C^r(W)$ with stress $S$ is attainable with bounded peaks~\eqref{eq:burnett}(i)--(iii) and a full $C^r$ product limit if and only if
\begin{equation}
  |B(X)|\le C|X|^{d/2}.
  \label{eq:half-order}
\end{equation}
If instead the first nonzero stress degree is $m$ and only a higher-order patch reserve $A(x,v)\ge c|x|^s$ ($s>m$ even) is available on an open initial direction patch, then $|B(X)|=O(|X|^{m/2})$ remains universally necessary, while $|B(X)-A_F(X)|=O(|X|^{s/2})$ is sufficient for the resulting smooth equal-power quotient $A_F$.
\end{theorem}

Theorem~\ref{thm:6} is proved in Supplemental Material, Part~I, App.~D.2 using the local optical reserves of Part~II, Proofs, Secs.~2.4--2.6, 4, 11, and 12. Necessity of~\eqref{eq:half-order} is immediate from Theorem~\ref{thm:5}: for \emph{every} representing angular law, $|A_F|$ and $\|H_F\|$ are bounded by $C S(n,n)=O(|X|^d)$, so~\eqref{eq:cost-test} forces $|B(X)|\le C|X|^{d/2}$. For sufficiency, Theorem~\ref{thm:5} guarantees two disjoint finite sets of rays inside any open patch whose mixed column maps $D_{ka}$ each span $U$. Because the leading term lies in $\interior\mathcal K_d$, the optical inverse of Theorem~\ref{thm:7} below permits reserving small positive multiples of $|x|^d$ on both disjoint ray groups before inverting the residual stress. On the unit spacetime sphere $|X|=1$, at most one direction satisfies $x-tv=0$, so at least one entire spanning group remains strictly positive at every spacetime direction. Its Gram matrix therefore satisfies
\begin{equation}
  H_{\mathrm{extra}}|_U \succeq c|X|^d\,1,\qquad S(n,n)\asymp |X|^d.
  \label{eq:Hextra}
\end{equation}
Using only this fixed finite reserve group in~\eqref{eq:cost-test} gives squared cost at most $C|B-A_F|^2/|X|^d$, bounded under~\eqref{eq:half-order}, and the finite-multiplicity wave displacement formula~\eqref{eq:mult} yields bounded peaks and a full $C^r$ product after completion by pure coordinate squares. A smooth linear lift of $S$ always satisfies~\eqref{eq:half-order}, while adding a nonzero smooth section of $U$ times $x_1^{d/2}$ demonstrates sharpness of the exponent $d/2$. When only a higher-order patch reserve of degree $s>m$ exists---for example, initial density $(v\cdot x)^2+|x|^4$ with $m=2$ and $s=4$---the reserved Gram matrix obeys $H_{\mathrm{extra}}|_U\succeq c'|X|^s 1$, separating the order-$m/2$ necessary bound on $B$ from the order-$s/2$ sufficient bound on $B-A_F$.

\subsection{Local bounded-peak realization and analytic metric criterion}

The optical representation powering Theorem~\ref{thm:6} resolves the local bounded-peak converse for arbitrary smooth gases on analytic conformal structures (without symmetry, smallness, or a common wavelength) and characterizes real analytic scalar-flat Einstein--Vlasov metrics locally. The complete statements and proofs constitute Supplemental Material, Part~II, Theorems~1--4, Proofs, Secs.~1--5, 7--9, 11--12, and Waves, Secs.~1--9.

\begin{theorem}[Local bounded-peak realization and analytic criterion]
\label{thm:7}
Let $g=\Omega^2 b$ be a four-dimensional Lorentzian metric near an event $o$, with $b$ real analytic and $\Omega>0$ smooth.
\begin{enumerate}
  \item \emph{Positive-energy smooth gas.} If~\eqref{eq:EV} holds with smooth finite initial third radial intensity on a spacelike disk through $o$ and $\rho=S(n,n)(o)>0$, there exist a two-sided neighborhood of $o$ and a vacuum sequence satisfying all four conditions~\eqref{eq:burnett}. In an orthonormal frame with Euclidean norm on ordered components, the infimum $\mathcal P(o,n)$ of $\limsup_j\sup_U|\nabla(g_j-g)|$ over neighborhoods $U\ni o$ and realizations~\eqref{eq:burnett} satisfies
  \begin{equation}
    \sqrt{8\rho}\le \mathcal P(o,n)\le 8\sqrt{\rho},
    \label{eq:peak-bracket}
  \end{equation}
  where the lower bound holds for every vacuum realization of any target metric.
  \item \emph{Analytic metric criterion.} If $g$ itself is real analytic, scalar-flat, and $S(o)\neq 0$, then local positive definiteness of $\Ric(o)$ as a covariant quadratic form is equivalent to $g$ being sourced locally by a smooth transported massless scalar on a common momentum annulus with strictly positive smooth angular intensity; either condition implies~\eqref{eq:burnett} and~\eqref{eq:peak-bracket}.
  \item \emph{Finite-order zeros and multi-color sectors.} Under the hypotheses of part~1 with $S(o)=0$, all four conditions~\eqref{eq:burnett} hold with $\mathcal P(o,n)=0$ whenever either (a) the first nonzero spacetime Taylor term $T$ of $\Omega^2 S$ has even degree $m$ and lies in $\interior_{\mathcal P_m}\mathcal K_m$, or (b) on an open patch of initial directions the incident density satisfies $A(x,n)\ge c|x|^d$ ($c>0$, $d$ even) on a small disk. For real analytic scalar-flat $g$ with leading term $S_d$ ($d\ge 0$ even), $S_d\in\interior\mathcal K_d$ is equivalent to a local smooth annular gas whose initial degree-$d$ form is strictly positive on an open direction patch, and extends to finitely many disjoint open sectors of initial directions with prescribed analytic conserved trace-free sector histories summing to $S$.
\end{enumerate}
\end{theorem}

Four mechanisms drive Theorem~\ref{thm:7}:

\emph{1. Five-spacetime, four-initial analytic inversion.}---Working first on the analytic representative $b$ (since $S_b=\Omega^2 S$ is conserved and trace-free for $b$ and null phases are conformally invariant), pick five equispaced directions $n_s(u)$ along a latitude $n_z=u_0+u$ inside an open sector and four affinely independent off-latitude directions $h_a$. Their nine null squares form a basis: any sky quadratic vanishing at the five latitude points vanishes on the whole circle, leaving an affine factor killed by the four anchors. Reading the five latitude coordinates $Q(S_b)$ fixes the difference of two conserved trace-free tensors to a combination of the four $h_a$ squares, whose linear independence reduces conservation to four scalar transports determined by the initial normal components. In a moving longitudinal coordinate $z-u_0t$, conjugating the formal angular-moment hierarchy $m_j$ in $u$ by the analytic five-column observation matrix and writing $w=\iota F+JZ$ (with right shift $J$ and left shift $D$, $DJ=1$) makes the coefficient of $\partial_z Z$ equal to $1$ at $o$. Analytic Cauchy evolution in the \emph{spatial} variable $z$ on sequence spaces $X_r$ (norm $\sup_j r^{-j}|m_j|$) therefore produces a bounded linear formal inverse for both spacetime and initial observations, preserving every order of vanishing (Part~II, Proofs, Secs.~2.1--2.4).

\emph{2. Two-radius conversion to positive summable beams.}---A formal moment sequence in $X_r$ need not be a measure. At each spatial Taylor degree $d$, matching moments through degree $L_d=L_0+K_0 d$ by real Chebyshev nodes in $[-\delta,\delta]$ with $r=\delta/2$ and $\delta/R<1/16$ gives total variation $O(3^{L_d})$ while making the moment discrepancy in the \emph{wider} angular radius $R$ decay as $2(3\delta/R)^{L_d+1}$. Because forward observation of a degree-$d$ spatial monomial costs at most $CB^d$ on the \emph{original} observation polydisk $U$, choosing $K_0$ and $L_0$ makes the error operator $\mathcal E$ have norm $<1/2$ on $U$. Inverting $1+\mathcal E$ once avoids repeated domain shrinkage, and reserving positive weights $\lambda 2^{-j}|x|^m$ on the real nodes for $j>m$ absorbs all signed corrections on a fixed smaller disk. This yields a countable exact positive optical representation $S=\sum_i q_i A_i k_i^{\otimes 2}$ with $\sum_i\sqrt{q_i}<\infty$ and uniformly smooth $A_i$. Replacing discrete nodes by spherical-harmonic projections $\mathcal H_{l_j}$ (or sector bump Riesz polynomials) yields the smooth annular gas of part~2 and part~3 (Part~II, Proofs, Secs.~1, 2.4--2.5, 9).

\emph{3. Chebyshev cubature bridge for nonanalytic gases and exact rank distinction.}---When the gas is only smooth (not analytic), subtracting the spatial Taylor polynomial through degree $m$ and expanding the smooth remainder on a cube of radius $a$ in Chebyshev polynomials $T_\alpha(x/a)$ lets positive cubature of degree $L(d+1)$ approximate each transport kernel so that the \emph{sum of the cubature errors} is analytic on a polydisk $U_a$, while paying for negative weights with positive reserves $4a|v||x|^m$ that cost only $O(a)$ in $\mathcal K_m$ (Part~II, Proofs, Secs.~3, 7, 11). If only a higher-order patch reserve $A(x,n)\ge c|x|^d$ holds (even at a boundary point of $\mathcal K_m$), matching the curved spacetime Taylor coefficients through degree $d$ by a single finite positive angular rule exposes a strict degree-$d$ residual (Part~II, Proofs, Sec.~12). Notably, the spacetime cone $\mathcal K_2$ is strictly larger than the initial-coefficient cone: for $H_2(x,n)=(a(n)\cdot x)^2$ with $a(n)=(n_1^2,n_2^2,n_3^2)$, every initial form has rank one and lies on the initial-cone boundary, yet $T\in\interior\mathcal K_2$. Both direct algebraic elimination modulo $n_1^2+n_2^2+n_3^2-1$ and an exact symbolic rank verification over $\mathbb Q$ (no numerical sampling or floating-point rounding) confirm $\operatorname{rank}(M)=\operatorname{rank}(Ma)=74$ ($41+33$), whereas $a(n)=n$ drops to $\operatorname{rank}(Mn)=55$ ($30+18+7$), leaving $(n\cdot x)^2$ on the boundary of $\mathcal K_2$ where the fourth-order reserve $(n\cdot x)^2+|x|^4$ still succeeds (Part~II, Proofs, Secs.~11--12 and exact rank verification).

\emph{4. Fixed-list vacuum waves on one common neighborhood.}---Given~\eqref{eq:EV} decomposed as $S=\sum_i q_i A_i k_i^{\otimes 2}$ with $\sum_i\sqrt{q_i}<\infty$, truncating at $N$, adding a vanishing positive floor $\eta_N$ for smooth roots, and solving local conformal Dirichlet constraints and Einstein--stream evolution gives exact smooth stream metrics $b_N\to g$ on a fixed neighborhood independent of $N$ (using a corrected Raychaudhuri equation canceling gauge derivatives and an integrated wavefront Bochner estimate controlling both components of screen shear; Part~II, Waves, Secs.~2--4, adapted from~\cite[Supplement, Part~I]{Wen140}). At each fixed $N$, choosing separated frequency multipliers $c_i=R^i$ builds a third-order geometric-optics profile $m=b_N+\lambda a+\lambda^2 p+\lambda^3 c$ with $\Ric_{\mathsf D}(m)=O(\lambda^2)$ via Bianchi compatibility, repairs vacuum initial constraints on a ball whose size depends only on the uniform fourth moments of $\partial\gamma,K$ (independent of $N$, cf.~\cite{Data}), and propagates the exact vacuum metric $G=m^\psi+\lambda^2 w$ by shifting phases and coordinate gauge source together, $\theta_A=v_A/\lambda+\lambda\psi_A$ with $2L_A\psi_A=J_\lambda w(L_A,L_A)$ (Part~II, Waves, Secs.~5--9; cf.~\cite{One,Many}). Controlling the wave--transport commutator $[\Box_b,L_A/L_A^0]$ and using two-dimensional plaque Sobolev embedding for the diagonal null shift square $b^{-1}(d\psi_A,d\psi_A)$ yields $\partial(G_{N,h}-b_N)=-\sqrt{8}\sum_{i\le N}\sqrt{d_{i,N}}\,k_{i,N}\otimes P_{i,N}\sin(c_i\phi_{i,N}/h)+o_N(1)$ on the preassigned neighborhood. Selecting $h_N$ last gives~\eqref{eq:burnett} with smooth product $\mu=4\sum_i d_i k_i^{\otimes 2}\otimes P_i^{\otimes 2}$. Factoring the central trace-free positive matrix $S(o)=BB^t$ into at most four null squares gives the upper bound $8\sqrt{\rho}$ in~\eqref{eq:peak-bracket}, while Lemma~\ref{lem:2} (or~\cite{Alexandre}) gives $\tr_{\mathrm{Eucl}}\mu\ge 8S(n,n)$ and hence $\sqrt{8\rho}$ (Part~II, Proofs, Sec.~8).

\subsection{Necessary transport test at zeros and geometric limits of local sufficiency}

At a vacuum point where $S(o)=0$, positive transport, even with singular angular measures, imposes a sharp matrix constraint on the first nonzero spacetime jet, separating transport failure from polarization obstructions. Together with three structural limits proved in Part~II, this delineates the exact reach of Theorem~\ref{thm:7}.

\begin{proposition}[Zero-order transport test, threshold family, and geometric limits]
\label{prop:8}\leavevmode
\begin{enumerate}
  \item \emph{Universal matrix inequality.} Suppose $S=\Ric(g)$ admits a positive transported null representation (in particular, by~\cite{Alexandre}, whenever $g$ is a local uniform limit of smooth vacua with local $L^p$ first derivatives for some $p>3$). If $S$ vanishes at an interior event $o$ with first nonzero Taylor term of finite degree $2m>0$, then for every unit timelike vector $n$ and every $u\in[-1,1]$,
  \begin{equation}
  \begin{split}
    \mathcal H_n(u)={}&\sum_{j=0}^m
    \frac{(1-u^2)^j u^{2m-2j}}{4^j(j!)^2(2m-2j)!} \\
    &\times\bigl(\nabla_n^{2m-2j}\Box_g^j S\bigr)(o)\succeq 0
  \end{split}
  \label{eq:Hn}
  \end{equation}
  as a covariant quadratic form on all real vectors, where $\Box_g=\nabla^a\nabla_a$. In particular $(\Box_g^m S)(o)\succeq 0$ (trace-free). At \emph{any} event, including nonzero stress, $(\Box_g S)(o)(Z,Z)\ge 0$ for every $Z\in\ker S(o)$.
  \item \emph{Exact analytic threshold family.} For $1/4\le b\le 1$ and $c=2+b$, there exist real analytic scalar-flat metrics $g_b=\eta+O(|X|^4)$ whose Ricci tensor equals $S_2+S_4+O(|X|^6)$, where $R=|x|$,
  \begin{equation}
  \begin{split}
    (S_2)_{00} &= (1+3b)R^2+3ct^2,\quad (S_2)_{0i}=2ct x_i, \\
    (S_2)_{ij} &= x_i x_j+(bR^2+ct^2)\delta_{ij},
  \end{split}
  \label{eq:S2family}
  \end{equation}
  and $S_4$ is the uniform sky average of $(-1,v)^{\otimes 2}|x-tv|^4$. Every member has positive definite $\Ric(g_b)$ on a punctured neighborhood of $o$, while $H_b(u)=\mathcal H_n(u)(n,n)=3b-\tfrac32+\tfrac{15}{2}u^2$ and $(\Box_g S)(o)=(4b-2)\operatorname{diag}(3,1,1,1)$. On any neighborhood containing $o$,
  \begin{align}
    b\ge\tfrac12 &\Longleftrightarrow \text{positive local transport} \nonumber\\
    &\Longleftrightarrow \text{smooth annular gas} \nonumber\\
    &\Longleftrightarrow \text{Burnett realization~\eqref{eq:burnett}}.
    \label{eq:b-equiv}
  \end{align}
  \item \emph{Geometric limits of local sufficiency.} (a)~In synchronous metrics $\gamma=a^2\exp(2t^2 B(t,x))$ ($R(g)=0$, $a(0)=1$, $a_t(0)=h\neq 0$, $0<2\|B(0)\|_{\mathrm{op}}<h^2$), a residual analytic subset admits smooth annular gases and~\eqref{eq:burnett} yet admits no finite family of smooth separately conserved geodesic null streams near $o$. (b)~In Minkowski space, $S=\operatorname{diag}(3,1+\varepsilon q(t),1-\varepsilon q(t),1)$ with $q(t)=\sum_{j\ge 1} e^{-2^{j/4}}\cos(2^j t)$ is smooth, conserved, trace-free, and strictly positive definite, yet lies outside the range of positive transport. (c)~On the static Cauchy domain of $g=-r\,dt^2+\tfrac74 dr^2+r^2d\omega_{S^2}^2$ given by $R-|t|>1/50$ and $R+|t|<3$ ($R=\sqrt{7r}$, from~\cite[Supplement, Sec.~G7]{Wen140}), a smooth annular gas satisfies~\eqref{eq:EV}, yet every representing law forces rays of negative Jacobi index, ruling out any single regular real eikonal family across the full domain (and persisting under small smooth background perturbations).
\end{enumerate}
\end{proposition}

Full proofs appear in Supplemental Material, Part~II, Sec.~6 and Proofs, Secs.~6, 10, and 13. Inequality~\eqref{eq:Hn} is derived by logarithmically averaging rescalings of the launch measure around $o$ to obtain a dilation-invariant flat tangent measure, then identifying all even moments of the cosine $u=\hat y\cdot v$ via Gaussian spatial tests against the polynomial model $|y|^{2m}H_Z(\hat y\cdot v)$ (where $\Box$ acts as the transverse Laplacian). Note also that joint smoothness of the initial third radial intensity in Theorem~\ref{thm:7} is strictly stronger than a smooth bounded punctured-shell occupation with a hard upper cutoff, or even pointwise-smooth initial skies (both distinctions are exhibited on an exact radiation cosmology in Part~II, Proofs, Sec.~5.1). In~\eqref{eq:b-equiv}, the branch $b<1/2$ fails already at transport---so it supplies no input Einstein--Vlasov gas---even though every event $x\neq 0$ admits a local realization by Theorem~\ref{thm:7}. At equality $b=1/2$, $S_2$ lies on the boundary of $\mathcal K_2$, yet transporting $(15/2)(y\cdot v)^2$ on the actual metric $g_{1/2}$ produces $S_2+O(|X|^6)$ (because $g_{1/2}-\eta=O(|X|^4)$), leaving a conserved trace-free residual starting with the strict quartic $S_4$ to which Theorem~\ref{thm:7} applies.

The three geometric limits in part~3 explain precisely what Theorem~\ref{thm:7} does \emph{not} bypass: (a)~jet-count comparison ($5\binom{m+4}{4}$ trace-free Ricci jets vs.\ $4N\binom{m+3}{3}$ stream parameters) shows that countable optical representations are genuinely required even at analytic positive-energy points; (b)~testing~\eqref{eq:EV} with a Gevrey-two spatial bump bounds time derivatives by $C^{2k+1}((2k)!)^2$, contradicting the $k^{8k}$ growth of $q^{(2k)}(0)$ and showing that a nonanalytic local inverse must exploit the kinetic range rather than conservation alone; and (c)~on the static domain $R-|t|>1/50$, $R+|t|<3$, isotropy puts at least $1/9$ of the energy at $t=0,R=1$ into transverse speed squared $\ge 5/8$, whose rays sweep spherical angle $\ge\sqrt{7}\arctan(6\sqrt{10}/7)>\pi$ on $|t|\le 3/4$, creating a Jacobi field with two interior zeros and negative index form that forbids a globally regular symmetric Riccati screen matrix $B$.

\section{Positive Mechanism II: Continuous Inclinations in Transverse Strips}
\label{sec:strips}

While Theorem~\ref{thm:7} uses local analyticity to convert a continuum of directions into summable discrete beams, Theorem~\ref{thm:4}'s smooth scalar spacetime is neither analytic nor uniformly bounded in angular density, and carries a genuinely continuous spectrum of inclinations together with a longitudinal energy current. Supplemental Material, Part~III resolves this nonanalytic inhomogeneous regime on a prescribed compact three-torus slab by distributing neighboring inclinations into thin transverse strips.

\begin{theorem}[Inhomogeneous slabs with a continuum of inclinations]
\label{thm:9}
Let a smooth solution of~\eqref{eq:EV} on a compact slab $I\times\mathbb T^3$ (spatial periods $2\pi$, preparation slice $t=0\in I$) have the form
\begin{equation}
\begin{split}
  g={}&g_{00}(t,X)dt^2+2g_{01}(t,X)dt\,dX \\
    &+a(t,X)^2 dX^2+r(t,X)^2(dY^2+dZ^2),
\end{split}
\label{eq:slab-metric}
\end{equation}
with $a,r>0$, spacelike slices, and timelike coordinate time lines. Averaging the initial gas over $(Y,Z)$ and integrating $s^3 f\,ds\,\sin\theta\,d\theta\,d\varphi$ over radius and azimuth $\varphi$ (with Euclidean unit spatial covector $p_X=\cos\theta$), assume:
\begin{enumerate}
  \item The resulting coordinate mass is $A(X,\theta)\,d\lambda(\theta)$ for a finite nonnegative inclination measure $\lambda$ on $[0,\pi]$ and nonnegative measurable profiles satisfying $\int\|A(\cdot,\theta)\|_{C^{14}_X}\,d\lambda(\theta)<\infty$.
  \item For rays of each constant initial inclination launched at $X=\xi$, the longitudinal map obeys $\partial_\xi X(t,\xi,\theta)\ge c>0$ throughout $I$.
\end{enumerate}
Then there exists a single sequence of smooth exact vacuum metrics satisfying~\eqref{eq:burnett}(i)--(iii) on the entire prescribed slab $I\times\mathbb T^3$, with continuous full derivative covariance
\begin{equation}
\begin{split}
  \mu={}&4\int_{[0,\pi]}\frac14\sum_{s=1}^4
  \frac{k_s^{\otimes 2}\otimes P_s^{\otimes 2}}{\sqrt{|\det g|}\,k_s^0} \\
  &\times\frac{A(\xi(t,X,\theta),\theta)}{\mathcal J(t,\xi(t,X,\theta),\theta)}\,d\lambda(\theta),
\end{split}
\label{eq:strip-mu}
\end{equation}
where $s$ runs over the four signed meridians
\begin{equation}
  (\cos\theta,\pm\sin\theta,0),\qquad (\cos\theta,0,\pm\sin\theta),
  \label{eq:meridians}
\end{equation}
$\xi(t,X,\theta)$ is the longitudinal backward foot, $\mathcal J=\partial_\xi X$, and $P_s$ are unit screen polarizations parallel-transported from smooth frames on each meridian. If $\int\|A(\cdot,\theta)\|_{C^m_X}\,d\lambda<\infty$ for every $m$, then $\mu$ is smooth and all four conditions~\eqref{eq:burnett} hold. The same conclusion holds starting directly from a transported measure on~\eqref{eq:meridians} provided $E\pm J$ are each strictly positive somewhere initially (or $S\equiv 0$).
\end{theorem}

\emph{Metric-only restoration in Theorem~\ref{thm:4}.}---Theorem~\ref{thm:9} directly proves part~2 of Theorem~\ref{thm:4} (Part~III, Corollary~1 and App.~I; Part~I, App.~E.6). On the circle of period $2\pi$, inserting a remote reflected copy translated by $\pi$ with inclination $\pi-\vartheta_j$ makes $\int J\,dX=0$, closing the periodic constraints~\eqref{eq:slab-metric} while leaving the initial data and second form identical on the inner patch. Because the fourth azimuthal harmonic averages to zero, the inclination measure $d\lambda_j=a_j^{1/2}(\vartheta_j)_*d\beta$ and normalized profiles $A_j(X,\vartheta)=a_j^{1/2}\chi_j(X)^2$ satisfy $\|\partial_X^m A_j\|_\infty\le C_m a_j^{1/2}h_j^{-m}$ at every order $m$, despite angular density peaks of size $\gtrsim a_j^{-1}$. Finite propagation speed identifies the periodic slab with the local evolution of Theorem~\ref{thm:4} on a common inner box, where the single strip sequence achieves all four Burnett conditions~\eqref{eq:burnett}. Including smooth even degree-zero direction symbols $a(x,[k])$ in the diagonal selection of the strip limit identifies the realized physical angular energy explicitly as the continuum of inclinations carried on the four signed meridians~\eqref{eq:meridians} (Part~I, App.~E.6).

\subsection{Key mechanisms of transverse-strip separation}

Because the Hamiltonian of~\eqref{eq:slab-metric} depends on $(p_Y,p_Z)$ only through $p_Y^2+p_Z^2$, equal weights on the four meridians~\eqref{eq:meridians} preserve the entire stress history. Four analytical steps convert this continuum into bounded-peak vacuum waves (Part~III, Apps.~C--G and Lemma~V):

\emph{1. Exact periodic constraints even across vacuum gaps.}---In initial proper distance $d\sigma=a(0,X)dX$ with $h=\partial_\sigma\log r$ and second-form eigenvalues $(P,Q,Q)$, the constraint combinations $E\pm J=-2\partial_\sigma(h\pm Q)+(h\pm Q)(\pm 2P-3h\pm Q)$ are nonnegative and strictly positive somewhere for any nonzero gas. Integrating around the circle forces $|Q|>|h|$ everywhere. Perturbing $P\mapsto P+\varepsilon\sgn Q$ creates a strictly timelike residual $(2\varepsilon|Q|,2\varepsilon h\sgn Q)$ absorbed by two fixed near-polar inclinations across all four azimuths, yielding exact slow Einstein--stream approximations $B_n\to g$ on the entire interval $I$ (Part~III, App.~E.2--E.3).

\emph{2. Controlling overlap by positive compression.}---Partition the label space once (before angular refinement) into $M$ groups of small diameter in both inclination and $C^0_X$ profile, and place the $n$ quantile bins of each group in adjacent even smooth strips of width $O(1/n)$ in the unused transverse coordinate $y=z/\delta_1$ ($z=Z$ for the $(X,Y)$ meridians). At leading order in $\delta_1$, the cell metric perturbation $U$ exerts a gravitational force $f_i$ obeying
\begin{equation}
  \partial_y f_i=-\sum_{l\,\text{active}}
  \frac{[B_n^{-1}(k_i,k_l)]^2}{B_n^{zz}\sqrt{|\det B_n|}\,k_i^0 k_l^0}
  (m_l-\bar m_l).
  \label{eq:cell-force}
\end{equation}
The kernel is nonnegative and vanishes for parallel rays, so only mass excess drives compression. Crucially, differentiating the cumulative mass primitive $\bar m_l\bigl(\int_0^{U_l} b_l^0(u)\,du-y\bigr)$ with respect to $X$ avoids differentiating the thin strip mask $b_j$, giving a slow Lipschitz flow bound that keeps neighboring inclinations aligned across the strip cell. A one-sided bootstrap closes the cell-Jacobian bound $J_l\ge 3/4$ and yields the resolution-independent amplitude bound $\sup\sum_i\sqrt{m_i}\le C_{M,T}$ (Part~III, App.~F).

\emph{3. Screen Hessian period gain and successive layering.}---Propagating an exact periodic optical layer at period $\delta_1$ faces a dangerous term: a transverse velocity error $e v_i^z$ multiplying the $O(\delta_1^{-1})$ cross-strip density gradient. On an active phase ($p_z=O(\delta_1)$), a vector $W=\partial_z+a^\alpha\partial_\alpha$ tangent to the spatial wavefront differs from $\partial_z$ by $O(\delta_1)$. Combining the two-dimensional screen Hessian inequality $\|Pf\|_2\le C(\|e_S^{ij}D_{ij}f\|_2+\|Df\|_2)$ with integration by parts against the cell-mean-subtracted phase error $f-f_0$ and the one-dimensional Poincar\'e inequality gains a full factor of $\delta_1$:
\begin{equation}
  |e\Theta_i|_s\le C\mathcal E,\quad
  |e v_i^z|_s\le C\delta_1\mathcal E \quad (i\text{ active}),
  \label{eq:period-gain}
\end{equation}
canceling the $O(\delta_1^{-1})$ gradient and closing the exact stability estimate on $I$ after a finite-order profile expansion (Part~III, Apps.~C--D). Because the first exact layer preserves translation and reflection in $Y$, the $(X,Z)$ meridians can then be separated in $Y/\delta_2$ on the inhomogeneous metric created by the first layer, choosing $\delta_2\ll\delta_1$ after fixing $\delta_1$ (Part~III, App.~G.1).

\emph{4. Periodic fixed-list vacuum realization.}---On the resulting two-period exact optical metric $b_*$, Lemma~V (Part~III, Vacuum Appendix) constructs exact periodic vacuum metrics on the whole slab $I\times\mathbb T^3$ with $\|G_h-b_*\|_\infty\le C_* h$ and uniform derivative error $O_*(\sqrt{h})$, solving the periodic vacuum constraints via a finite set of oscillatory tensor columns whose pointwise rank four comes from the affinely spanning ray directions without dividing by mean curvature. Selecting parameters in the strict hierarchy $n\to\delta_1\to\delta_2\to h$ yields a single sequence realizing~\eqref{eq:strip-mu}.

\subsection{Homogeneous equivalence, preparation cost, and radiative discontinuity}

Specializing Theorem~\ref{thm:9} to spatially homogeneous metrics clarifies when an inclination continuum is forced, what it costs in stream preparation, and how weak and continuous products separate even at fixed angular law (Part~III, Corollary~2, Theorem~2, and Apps.~H, J, K).

\begin{proposition}[Homogeneous criterion, preparation cost, and weak vs.\ continuous products]
\label{prop:10}\leavevmode
\begin{enumerate}
  \item \emph{Homogeneous four-way equivalence.} For any smooth regular metric $g=-dt^2+a(t)^2dX^2+b(t)^2(dY^2+dZ^2)$ on $I\times\mathbb T^3$ with $S=G(g)$, the following are equivalent: (a)~every finite stress test nonnegative on all conserved single-ray histories is nonnegative on $V(t)S(t)$ ($V=ab^2$); (b)~a single finite positive measure $\mu_0$ on the initial unit-energy sphere $\Sigma$ generates $V(t)S(t)$ for all $t\in I$; (c)~smooth exact vacua converge uniformly to $g$ with bounded spacetime $L^p$ first derivatives for some $p>3$; and (d)~there exists a realization satisfying all four Burnett conditions~\eqref{eq:burnett} with smooth product. When $a/b$ varies, $bVS_{tt}$ uniquely determines the spatially averaged law of $p_X^2$.
  \item \emph{Quantitative cost of nearly constant directions.} Consider the expanding homogeneous solution with $a(0)=b(0)=1$, unequal positive expansion rates $H_1,H_2$, and initially isotropic smooth gas of energy $M=2H_1H_2+H_2^2$, where $bVS_{tt}=M\int_0^1\sqrt{1+\sigma z}\,dz/(2\sqrt{z})$ with $\sigma=(b/a)^2-1$. For any sequence of smooth finite-stream exact metrics $b_j\to g$ in $C^1$ on a slab of positive duration whose initial Euclidean unit directions lie within $\eta_j$ of constants ($d_j=\|b_j-g\|_{C^1}+\eta_j\to 0$), letting $r_i^2$ be the Euclidean-normalized initial coordinate masses ($r_i\in H^1$), $B_j=\int\sum_i|r_i|$, and $F_j=\sum_i\int|D_x r_i|^2$ on the normalized torus, one has for all large $j$
  \begin{equation}
  \begin{split}
    \max_i\int r_i^2 &\le \frac{C}{\log(1/d_j)}, \\
    B_j^4(1+F_j)^3 &\ge c\log^2(1/d_j).
  \end{split}
  \label{eq:prep-cost}
  \end{equation}
  Moreover, choosing the vacuum wavelength $h$ sufficiently small relative to $\|b_*-g\|_\infty$ produces a diagonal satisfying~\eqref{eq:burnett} on this spacetime whose product of uniform metric error and second-derivative norm diverges.
  \item \emph{Weak vs.\ continuous products.} On the same isotropic-launch homogeneous metric, switching the initial polarization smoothly across a shrinking strip $|\sin X|\le 1/n$ from $P_+$ ($\sin X>0$) to $P_\times$ ($\sin X<0$) preserves~\eqref{eq:burnett}(i)--(iii) and the angular distribution, while $\mu_{tt\,XX\,XX}$ approaches $16M/15$ and $0$ on opposite open wedges meeting $(0,0)$, precluding any continuous representative; taking $P_+$ everywhere gives a smooth product on the same metric.
\end{enumerate}
\end{proposition}

Estimate~\eqref{eq:prep-cost} is proved by using the distributional Ricci difference and analytic interpolation of $\sum_i w_i\sqrt{1+sz_i}$ on an interior segment of aspect ratios $\sigma(t)$ to control all moments of $z=p_X^2$ up to order $\asymp\log(1/d_j)$, applying a Fej\'er-kernel polynomial peak test to bound $\max_i w_i$, and interpolating $\|r_i\|_2\le\|r_i\|_1^{2/5}\|r_i\|_6^{3/5}$ (Part~III, App.~J). Thus bounded absolute amplitudes ($B_j=O(1)$) force growing spatial amplitude gradients ($F_j\gtrsim\log^{2/3}(1/d_j)$) for nearly constant directions---precisely the freedom harnessed by transverse strips, and impossible with a uniform analytic majorant on the torus. At the same time, the strip mechanism has clear geometric limits: it requires an unused transverse coordinate tangent to the active wavefronts to obtain the period gain~\eqref{eq:period-gain}, and a positive longitudinal Jacobian $\partial_\xi X\ge c>0$ free of caustics.

\section{Remaining Open Problems}
\label{sec:open}

The results above isolate the exact boundary between universal metric obstructions, fixed-sky polarization costs, and the two positive mechanisms supplying bounded-peak realizations. Four concrete questions remain open:
\begin{enumerate}
  \item For the obstructed metric of Theorem~\ref{thm:1}, whether~\eqref{eq:burnett}(i)--(iii) hold with a non-$C^{26}$ product limit, or whether~\eqref{eq:burnett}(i), (ii), (iv) hold with concentrating gradients whose squares fail uniform integrability.
  \item For the continuous-sky positive regimes of Theorem~\ref{thm:4} (unmodulated, or modulated with $\beta\ge 1/2$), whether bounded peaks~\eqref{eq:burnett}(iii) can be achieved while retaining the continuous angular law.
  \item For a smooth massless Einstein--Vlasov solution with jointly smooth finite initial third radial intensity on a \emph{general smooth} (nonanalytic) conformal structure, whether local bounded-peak realizations~\eqref{eq:burnett} always exist.
  \item On a prescribed spacetime domain where unavoidable focusing destroys global regular optical graphs (such as the static radiation domain of Proposition~\ref{prop:8}), or on an arbitrary lifetime without domain-dependent strip group counts, whether a single exact vacuum sequence satisfies~\eqref{eq:burnett}.
\end{enumerate}

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25915794/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25915794}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}